\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt,headsep=9mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,46,62}
\definecolor{pine}{RGB}{0,91,87}
\usepackage[colorlinks=true,linkcolor=pine,citecolor=pine,urlcolor=pine,
  pdfauthor={Guoyu Wen},pdftitle={Primary pseudo-polynomials on sets of primes of positive lower density}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title{\vspace{-1.7em}\color{ink}\bfseries Primary pseudo-polynomials on sets of primes\\[3pt] of positive lower density}
\author{Guoyu Wen}
\date{}
\begin{document}
\maketitle
\vspace{-1.8em}
\begin{abstract}
Let $\mathcal P$ be a set of primes for which
$\beta=\liminf_{x\to\infty} x^{-1}\sum_{p\in\mathcal P,\,p\le x}\log p>0$.
Suppose that an integer sequence satisfies
$a_{n+p}\equiv a_n\pmod p$ for every $p\in\mathcal P$ and $n\ge0$.
We prove that if $\limsup_{n\to\infty}|a_n|^{1/n}<e^\beta$, then a
single polynomial over $\mathbb Q$ gives all the terms of the sequence.
This proves Kuperberg's conjecture when the density exists and
also covers prime sets with oscillating density. The proof uses an
integral minor to control denominators and a count of pairs of lattice
points to split a polynomial attached to a recurrence. A finite product
then bounds the last nonzero initial difference modulo arbitrarily
large primes in $\mathcal P$.
\end{abstract}

\section{The theorem and the cutoff problem}

Let $\mathbb N=\{0,1,\ldots\}$. For a set $\mathcal P$ of primes write
\[
 \theta_{\mathcal P}(x)=\sum_{\substack{p\le x\\p\in\mathcal P}}\log p,
 \qquad \beta=\liminf_{x\to\infty}\frac{\theta_{\mathcal P}(x)}{x}.
\]
Throughout, lower density refers to this normalization.
For an integer sequence $a=(a_n)_{n\ge0}$ put
$\rho=\limsup_{n\to\infty}|a_n|^{1/n}$.

\begin{theorem}\label{thm:main}
Suppose $\beta>0$ and
\[
 a_{n+p}\equiv a_n\pmod p \quad(n\ge0,\ p\in\mathcal P).
\]
If $\rho<e^\beta$, there is an $f\in\mathbb Q[T]$ such that
$a_n=f(n)$ for every $n\ge0$.
\end{theorem}

Kuperberg \cite[Definition~1.6 and Conjecture~1.7]{Kuperberg2022}
asked for this conclusion under the hypothesis
$\theta_{\mathcal P}(x)=\alpha x+o(x)$, with $\alpha>0$.
Her Theorem~1.8 gives it for
$\rho<\exp((\sqrt7/3-1/6)\alpha)$.
We use the definition in the published article.
The lower limit in Theorem~\ref{thm:main} makes a difference even
if one is free to pass to a subset of the available primes.
For example, the primes in the union of the intervals
$(4^k,2\cdot4^k]$, $k\ge0$, have lower density $1/3$,
yet no subset has a positive density limit (Section~9).

Ruzsa's original problem \cite{Ruzsa1971} imposes the congruence for
all positive steps. For the set of all primes, our assertion is the
stronger prime-step statement formulated by Delaygue and Rivoal
\cite[Conjecture~2]{DelaygueRivoal2021} and proved in Shen's
preprint \cite[Theorem~1.1]{Shen2026Ruzsa}. For earlier progress
under an analytic hypothesis, see \cite[Theorem~1.1]{Delaygue2026}.
Our argument builds on Shen's uniform cutoff, determinant estimates,
control of denominators and use of two residue digits.
We give a proof by polynomial elimination and finite determinants.
In particular, a single minor bounds a common denominator for an entire
family of coordinate rows (Section~3). A falling factorial and a
lattice point count yield rational splitting without a differential
system (Sections~4 and~5). We then choose rows whose indices admit
descent by $p$ and compare two expressions for one finite product
(Sections~7 and~8).

\paragraph{Initial differences.}
Write $(\Delta a)_n=a_{n+1}-a_n$, $b_j=(\Delta^j a)_0$ and
$B_j(T)=\binom Tj$, with $B_0=1$. We use the elementary identities
\[
 a_n=\sum_{j=0}^n\binom nj b_j,\qquad
 p\mid b_j\quad(p\in\mathcal P,\ j\ge p). \tag{1}
\]
Indeed, the shift on $a$ is $1+\Delta$, and in characteristic $p$
its $p$th power is $1+\Delta^p$. Thus $\Delta^p a$ vanishes
modulo $p$, as do all its further differences.
For the converse characterization see
\cite[Theorem~1(i) and Section~3]{DelaygueRivoal2021}.

For fixed $j$, (1) gives only finitely many prime divisors of $b_j$.
Following \cite[(1.5)]{Shen2026Ruzsa}, we seek a cutoff independent
of the prime. Specifically, we shall prove
\[
 \exists D\in\mathbb N\quad\forall U\in\mathbb N\quad
 \exists p\in\mathcal P,\quad p>U,\qquad
 p\mid b_j\quad\text{for every } j>D. \tag{2}
\]
Once (2) holds, fixing $j>D$ and taking $U=|b_j|$ forces $b_j=0$.

The prime set enters the argument twice. First we use (1) to obtain
a rank bound. The resulting integer denominators can then be studied
at \emph{all} primes, without any sequence congruence outside
$\mathcal P$. After fixing $D$ we return to $\mathcal P$ to select the
primes in (2). This separation allows long gaps in the prime set.

\paragraph{Shift convention.}
Extend $b$ by zero at negative indices once and for all. We work on
sequences indexed by $\mathbb Z$ and zero sufficiently far to the left.
We retain every term that a shift moves to a negative index. Put
\[
 (Ex)_n=x_{n+1},\qquad (Nx)_n=nx_n,\qquad X_j=B_j(N)b .
\]
Thus $P(N)E^i=E^iP(N-i)$. Every nonzero polynomial $g(E)$ over a
field acts injectively. At the first nonzero index of $x$ shifted
left by $\deg g$, only the leading term contributes. We may assume
$b\ne0$, since otherwise (1) proves the theorem.

\section{Two estimates for the same minor}

We adapt the choice of a minor with least possible sum of row indices
from Shen \cite[Lemma~5.1]{Shen2026Ruzsa}. We work with shifts of the
initial differences. Their original rows already supply the prime
factors from $\mathcal P$. A single binomial transformation of the
nonnegative rows then allows us to use the growth bound for $a$ without
changing the selected determinant.

Choose $0<t<w<u<\beta$ with $\rho<e^t$ and $w-t<1$. There are constants
$A,B\ge 0$ such that, for every integer $n\ge 0$,
\[
  \theta_{\mathcal P}(n)\ge un-A,\qquad |a_n|\le e^{B+tn}.
\]
For an integer $R\ge 1$, consider the $(R+1)^2$ integral columns
$E^iX_j$ with $0\le i,j\le R$. Number the rows by $v=n+R$,
starting at $v=0$, since all entries with $n<-R$ vanish.

\paragraph{Divisibility.}
Fix any $d\ge 1$ of these columns that are linearly independent over
$\mathbb Q$. Their rows span $\mathbb Q^d$, since a nonzero vector
annihilated by every row would give a dependence among the columns.
Choose a nonsingular square submatrix $G$ of order $d$ for which the
sum $S=\sum_{\alpha=1}^d v_\alpha$ of the row numbers is minimal.
At $n\ge 0$ the entry of $E^iX_j$ is
$\binom{n+i}{j}b_{n+i}$. By (1) the entire row is divisible by
the product of the primes in $\mathcal P$ up to $n$. Factoring these
products out of the determinant leaves a nonzero integer. Hence
\[
  \log|\det G|
  \ge \sum_{\alpha=1}^d
      \theta_{\mathcal P}\bigl(\max\{0,v_\alpha-R\}\bigr)
  \ge uS-(uR+A)d. \tag{3}
\]

\paragraph{Size.}
For $n\ge 0$, replace the entry $x_n$ of each column $x$ by
\[
  \lambda_n(x)=\sum_{k=0}^n\binom nk x_k,
\]
leaving the negative indices untouched. Select the same rows as for
$G$. In the multilinear expansion of the new determinant, any term
using an earlier row has either two equal rows or a smaller sum of row
numbers, so it vanishes. The coefficient of the original determinant
is one.

Put $z_j(n)=\lambda_n(X_j)$. For $n\ge j$ we have
\[
  z_j(n)=\binom nj\sum_{k=j}^n\binom{n-j}{k-j}b_k
        =\binom nj(\Delta^j a)_{n-j}.
\]
The first equality follows by multiplying the two binomial coefficients,
and the second by expanding the shift $(1+\Delta)^{n-j}$ on
$\Delta^j a$. For $0\le n<j$ we have $z_j(n)=0$.
Pascal's identity gives
$\lambda_{n+1}(x)-\lambda_n(x)=\lambda_n(Ex)$, whence
$\lambda_n(E^iX_j)=\Delta^i z_j(n)$ for all $n\ge 0$.
For $n\ge j$ the $j$th difference above has modulus at most
$2^j e^{B+tn}$. Using
$\binom nj(w-t)^j\le (1+w-t)^n\le e^{(w-t)n}$
and expanding the $i$th difference, we obtain
\[
  |\Delta^i z_j(n)|
  \le e^{B+wn}\left(\frac{2}{w-t}\right)^j(1+e^w)^i
  \qquad(n\ge 0).
\]
For $n<0$ every nonzero entry has the form $\binom kj b_k$ with
$0\le k=n+i<R$. Here $\binom kj\le 2^k$ and expansion of
$b_k=(\Delta^k a)_0$ gives $|b_k|\le e^B(1+e^t)^k$.
Thus all entries in row $v$ have modulus at most $e^{wv+O(R)}$,
uniformly in the choice of columns. Expanding the determinant gives
\[
  \log|\det G|\le wS+O(Rd)+\log(d!).
\]

Combining the two bounds yields $(u-w)S\le O(Rd)+\log(d!)$.
The row numbers are distinct and nonnegative, so $2S\ge d(d-1)$.
Consequently
\[
  \log(d!)\le d\log d\le \tfrac14(u-w)d^2+O(d)
      \le \tfrac12(u-w)S+O(d).
\]
It follows that $S=O(Rd)$ and hence
\[
  d=O(R),\qquad S=O(R^2),\qquad 0<|\det G|\le e^{O(R^2)}.
  \tag{4}
\]

\section{A fixed recurrence and a common denominator}

\paragraph{Minimal degree.}
For large $R$, (4) gives a nontrivial rational relation among the
$(R+1)^2$ columns. Since $B_0,\ldots,B_R$ form a basis for the
polynomials of degree at most $R$, this is a relation among
$E^iN^k b$. Among \emph{all} nonzero finite relations of this form
over $\mathbb Q$, with arbitrary nonnegative shifts, choose one of
least degree $r$ in $N$. Clear denominators and cancel the common
power of $E$ on the left, using injectivity. We obtain
\[
  \begin{gathered}
    \mathcal R b=0,\qquad
    \mathcal R=\sum_{\ell=0}^M E^\ell R_\ell(N)
              =\sum_{k=0}^r q_k(E)N^k,\\
    H=R_0\ne 0,\qquad Q=q_r\ne 0 .
  \end{gathered}
  \tag{5}
\]
All coefficient polynomials are integral. Fix $M\ge 1$ as an upper
bound for the shifts, allowing $R_M=0$. Since $b\ne 0$ and $Q(E)$
is injective, $r\ge 1$. By the minimality of $r$, the components
$Y_k=N^k b$ of
$Y=(b,Nb,\ldots,N^{r-1}b)^{\mathrm t}$ are linearly independent
over $\mathbb Q[E]$.

\paragraph{Reduction of the degree.}
We calculate with formal sums in which all powers of $E$ are on the
left. The multiplication rule is
\[
  \bigl(E^i f(N)\bigr)\bigl(E^\ell g(N)\bigr)
      =E^{i+\ell} f(N-\ell)g(N).
\]
This rule is associative and agrees with composition on sequences.
We write $Q$ for $Q(E)$ when it acts as a multiplier. If the current
expression $V$ has $N$-degree $j\ge r$ and leading coefficient
$A_j(E)$, make the replacement
\[
  V\longmapsto QV-A_j(E)N^{j-r}\mathcal R. \tag{6}
\]
The translation $N\mapsto N-\ell$ preserves the leading coefficient
of each power of $N$. Thus the coefficient of $N^j$ cancels, while
the degree in $E$ increases by at most $M$. On applying the new
expression to $b$ we get $Q(Vb)$ by (5). Once the degree is below
$r$, simply multiply by $Q$ at each remaining step.
Starting with $B_j(N)$, perform $L$ steps for each $0\le j\le L$.
Since $r\ge 1$, the resulting expressions have $N$-degree below $r$.
They give coordinate rows
\[
  Q^L X_j=W_{j,L}(E)Y,\qquad
  W_{j,L}\in\mathbb Q[E]^r,\qquad
  \deg W_{j,L}\le ML\quad(0\le j\le L).
  \tag{7}
\]
Here the degree of a row is the largest degree of its entries.
Independence of the components of $Y$ makes each row unique.

\paragraph{One minor for all prime divisors.}
For $L\ge 1$ let $d_L$ be the least positive integer clearing every
coefficient of every row in (7). Consider the full family of columns
\[
  E^i Y_k,\qquad 0\le i<(M+1)L,\qquad 0\le k<r .
\]
These $r(M+1)L$ columns are independent over $\mathbb Q$.
Take $R=\max\{(M+1)L,r\}$ and choose a new minor $G$ of least
row-number sum using \emph{all} these columns. The argument of
Section~2 applies directly to this family. Indeed, for each $k<r$,
$T^k$ is an integral combination of $B_0,\ldots,B_k$, with
coefficients given by the initial differences of $T^k$. These fixed
combinations preserve row divisibility and change the size bounds
by at most a constant factor depending on $r$. Thus (4) holds for
this $G$, which we now keep fixed.

Put $U_j=d_L W_{j,L}\in\mathbb Z[E]^r$. For any prime $\ell\mid d_L$,
minimality of $d_L$ gives some $j$ for which $U_j$ is nonzero modulo
$\ell$. Write each of the $L$ rows $E^iU_j$, $0\le i<L$, as a
column of coefficients in the basis indexed by the pairs above.
All powers of $E$ fit, since $ML+L-1<(M+1)L$. These columns are
independent modulo $\ell$. Indeed, a dependence would give a
polynomial of degree less than $L$ annihilating a nonzero component
of $U_j$ in $\mathbb F_\ell[E]$. Complete them with standard basis
columns to an integral square matrix $V_\ell$ with
$\ell\nmid\det V_\ell$.

The first $L$ columns of $GV_\ell$ are the restrictions of
$d_L E^i Q^L X_j$ to the chosen original rows. Every entry of these
columns is divisible by $d_L$. Taking determinants gives
$v_\ell(\det G)\ge L v_\ell(d_L)$, where $v_\ell$ denotes the
exponent of $\ell$. Although $j$ and $V_\ell$ may vary with $\ell$,
the determinant on the left is the same for all $\ell$. Since
$R=O(L)$, (4) gives a constant $C$ independent of $L$ such that
\[
  d_L^L\mid\det G,\qquad \log d_L\le CL\quad(L\ge 1).
  \tag{8}
\]

\section{Reduction of a falling factorial modulo many primes}

In this section and the next, primes range over \emph{all} primes.
We use only the integer denominators and the formal recurrence
obtained above. Write $\theta(x)=\sum_{p\le x}\log p$.

\paragraph{Two elementary bounds.}
We shall use
\[
  \theta(x)\le C_\theta x\quad(x\ge 0),\qquad
  \sum_{p\le n}\frac{\log p}{p}\ge \log n-O(1)\quad(n\ge 1).
  \tag{9}
\]
For the first bound take $C_\theta=\log 4$. To prove
$\prod_{p\le n}p\le 4^n$ by induction, start with $n=0,1$.
For $n=2m$, the product over $(m,2m]$ divides
$\binom{2m}{m}\le 4^m$. For $n=2m+1\ge 3$, the product over
$(m+1,2m+1]$ divides $\binom{2m+1}{m}\le 4^m$, since the two
central coefficients are equal. Applying induction at $m$ and $m+1$,
respectively, proves the claim.

Multiplication of $(1+1/j)^j\le e$ for $1\le j<n$ gives
$n^n/n!\le e^{n-1}$. Counting multiples of prime powers gives
$v_p(n!)=\sum_{a\ge 1}\lfloor n/p^a\rfloor\le n/(p-1)$.
Consequently
\[
  \log n-1\le \frac{\log(n!)}{n}
             \le \sum_{p\le n}\frac{\log p}{p-1}.
\]
For $\phi(x)=(2+\log x)/x$, the inequality
$p\log(p/(p-1))\le p/(p-1)\le 2$ implies
\[
  \frac{\log p}{p(p-1)}\le \phi(p-1)-\phi(p).
\]
The same inequality holds with any integer at least two in place
of $p$, so the sum of these errors is at most $\phi(1)=2$ by
telescoping. This proves the second bound in (9).

\paragraph{An integral identity.}
Fix $n\ge r$ and put $P_n(T)=\prod_{j=0}^{n-1}(T-j)=n!B_n(T)$.
Starting with $P_n(N)$, use the $n$ steps of the reduction in
Section~3, keeping track of the multiples of $\mathcal R$ subtracted
in (6). This gives a formal identity
\[
  \begin{gathered}
    Q^n P_n(N)=\left(\sum_{i\ge 0} E^i A_i(N)\right)\mathcal R+V,\\
    \deg A_i\le n-r,\qquad \deg_N V<r .
  \end{gathered}
  \tag{10}
\]
All sums are finite and all coefficients are integers. Each new
left multiplier of $\mathcal R$ in (6) has $N$-degree at most $n-r$,
and subsequent left multiplications by $Q$ preserve this bound.
Applying (10) to $b$ and using uniqueness in (7) shows that the
coefficient row of $V$ in $1,N,\ldots,N^{r-1}$ is $n!W_{n,n}$.

For any prime $p$ with $v_p(d_n)<v_p(n!)$, every coefficient of $V$
is therefore divisible by $p$. For primes $p\le n$ failing this
inequality, we have
$v_p(d_n)\ge\lfloor n/p\rfloor\ge n/(2p)$. Their total contribution
to the sum in (9) is at most
\[
  \sum_{\substack{p\le n\\v_p(d_n)\ge v_p(n!)}}
       \frac{\log p}{p}
  \le \frac{2}{n}\log d_n\le 2C
\]
by (8). We also discard the finitely many primes for which every
coefficient of $Q$ or every coefficient of $H$ is divisible by $p$.
This costs a further bounded amount, independent of $n$.

\paragraph{The least power of the shift.}
For any remaining $p\le n$, reduce (10) coefficientwise modulo $p$,
writing bars for reductions. At each power of $E$ we compare
coefficients in the polynomial ring $\mathbb F_p[N]$. In particular,
we impose no relation $N^p=N$ even when $n\ge p$.
Since $\overline Q\ne 0$ and $P_n$ is monic, the left side is nonzero.
On the right $\overline V=0$, so there is a least $i$ with
$\overline A_i\ne 0$. In the product on the right, the pair of
indices $j,\ell$ contributes
\[
  E^{j+\ell}\overline A_j(N-\ell)\overline R_\ell(N).
\]
Thus every power below $E^i$ has zero coefficient, and the
coefficient of $E^i$ is $\overline A_i(N)\overline H(N)\ne 0$.
The same power must occur first on the left, where its coefficient
is a nonzero scalar multiple of $\overline P_n(N)$. Hence
\[
  \overline A_i(T)\overline H(T)=\lambda_p\overline P_n(T),
  \qquad \lambda_p\in\mathbb F_p^\times .
\]
The degrees on the left are at most $n-r$ and $r$, respectively,
and their sum is $n$. It follows that $\deg\overline H=r$ and that
$\overline H$ splits into linear factors over $\mathbb F_p$,
possibly with repetitions. By (9) and the bounded losses above,
such primes exist for every sufficiently large $n$. In particular,
(5) gives
\[
  \deg H=r,\qquad Q(0)=[T^r]H\ne 0. \tag{11}
\]

\section{Rational splitting by a lattice point count}

Suppose $H$ has an irreducible factor over $\mathbb Q$ of degree
$d\ge 2$. Choose a primitive integral representative
$g(T)=\sum_{i=0}^d c_i T^i$ of this factor. Write
$m_0 H=g h_0$ with $h_0\in\mathbb Z[T]$ and $m_0$ a positive
integer, by clearing denominators. Since $g$ and its formal
derivative $g'$ are coprime over $\mathbb Q$, there are
$f_1,f_2\in\mathbb Z[T]$ and a nonzero integer $m_1$ with
$f_1g+f_2g'=m_1$. Let $\mathcal G_n$ be the set of primes retained
in Section~4 up to $n$, excluding also the divisors of $m_0m_1c_d$.
Then $\overline g$ has degree $d$, divides the split polynomial
$\overline H$, and is coprime to its derivative. In particular it
has $d$ distinct roots in $\mathbb F_p$ for every $p\in\mathcal G_n$.
The additional exclusions are fixed, so (9) gives
\[
  \sum_{p\in\mathcal G_n}\frac{\log p}{p}\ge \log n-O(1).
  \tag{12}
\]
The set $\mathcal G_n$ itself may depend on $n$.

\paragraph{A product over ordered pairs.}
Take $n=h^2$ for a positive integer $h$. In this count $a,b$ denote
integer coordinates. For every ordered pair of distinct points in
$\{0,\ldots,h-1\}^2$ with difference $(a,b)$, include in the product
$Z$ one factor $|G(a,b)|$, where
\[
  G(a,b)=\sum_{i=0}^d c_i a^i b^{d-i}.
\]
If $b\ne 0$, then $G(a,b)=b^d g(a/b)\ne 0$ because $g$ has no
rational root. If $b=0$, then $G(a,b)=c_d a^d\ne 0$. Thus $Z$ is
a positive integer. Its $n(n-1)$ factors are each at most
$h^d\sum_i|c_i|$, so
\[
  \log Z\le d n^2\log h+O(n^2). \tag{13}
\]

\paragraph{Counting contributions from the roots.}
Fix $p\in\mathcal G_n$. For a root $z$ of $\overline g$, group the
points $(x,y)$ by the residue of $x-zy$ modulo $p$. If the class
sizes are $m_c$ for $c\in\mathbb F_p$, the number of ordered pairs
of distinct points in the same class is
\[
  \sum_c m_c(m_c-1)=\sum_c m_c^2-n\ge n^2/p-n
\]
by Cauchy--Schwarz. Each such pair satisfies $a\equiv zb\pmod p$
and hence $p\mid G(a,b)$. If a pair is counted for two distinct
roots, then $p\mid a$ and $p\mid b$. Homogeneity gives
$p^d\mid G(a,b)$ in that case, covering all $d$ possible counts.
Summing first over roots and then over primes yields
\[
  \begin{aligned}
    v_p(Z)&\ge d(n^2/p-n) \qquad (p\in\mathcal G_n),\\
    \log Z
      &\ge d n^2\sum_{p\in\mathcal G_n}\frac{\log p}{p}
             -d n\sum_{p\in\mathcal G_n}\log p\\
      &\ge d n^2\log n-O(n^2).
  \end{aligned}
\]
Indeed, the first sum loses at most a constant in (12), and the
subtracted term is bounded by $dn\theta(n)\le dC_\theta n^2$.
Since $\log n=2\log h$, this contradicts (13) as $h\to\infty$.

Every irreducible factor of $H$ over $\mathbb Q$ is therefore linear.
By (11) we can write, with $\lambda\in\mathbb Q^\times$,
\[
  H(T)=\lambda J(T),\qquad
  J(T)=\prod_{\nu=1}^r(v_\nu T-u_\nu),\qquad
  D=\max_{1\le\nu\le r}\{1,|u_\nu|,v_\nu\}.
  \tag{14}
\]
Here $u_\nu\in\mathbb Z$ and $v_\nu\in\mathbb Z_{>0}$, and roots
are listed with multiplicity. The integer $D$ is now fixed,
independently of the bound $U$ in (2).

\section{Choosing a prime from the prescribed set}

We now return to the primes in $\mathcal P$. The choice below adapts
\cite[Lemma~4.1]{Shen2026Ruzsa}. In our setting a dyadic interval
may contain no primes of $\mathcal P$, so we choose a dilation factor
using the lower bound from Section~2.

\begin{lemma}\label{lem:select}
For any fixed integer $A_*\ge1$ and any $U\ge0$, there are an integer
$L$ and a prime $p\in\mathcal P$ such that
\[
 U<p\le L<p^2,\qquad (v_p(d_L)+1)p A_*\le L . \tag{15}
\]
\end{lemma}

\begin{proof}
Fix an integer $H_*>1$ with $uH_*>C_\theta+1$. By (9) and the choice
of $u$, for every sufficiently large integer $y$ we have
\[
 \theta_{\mathcal P}(H_*y)-\theta_{\mathcal P}(y)
 \ge (uH_*-C_\theta)y-A\ge y .
\]
Take an integer $k>H_*A_*(C+C_\theta)$, then choose a sufficiently
large integer $y_0>\max\{U,H_*^k\}$. Put $L=H_*^k y_0$.
If the valuation bound in (15) failed for every $p\in\mathcal P$
in $(y_0,L]$, each of the disjoint intervals $(y,H_*y]$ with
$y=H_*^i y_0$, $0\le i<k$, would give
\[
 \sum_{\substack{y<p\le H_*y\\p\in\mathcal P}}
 (v_p(d_L)+1)\log p
 \ \ge\ \frac{L}{H_*y A_*}
 \big(\theta_{\mathcal P}(H_*y)-\theta_{\mathcal P}(y)\big)
 \ \ge\ \frac{L}{H_* A_*}.
\]
All intervals use the same $d_L$. Their total is at most
$\log d_L+\theta_{\mathcal P}(L)\le(C+C_\theta)L$, contradicting
the choice of $k$. Any prime so obtained exceeds $y_0$, and
$L<y_0^2$.
\end{proof}

\paragraph{Reserving enough rows.}
Fix the integers
\[
 a_*=r^2M+1,\qquad \kappa=r a_*,\qquad A_*=\kappa+r+1 .
\]
Given $U$ in (2), use Lemma~\ref{lem:select}, increasing $U$ first
to ensure $p>\max\{r,|Q(0)|,D(a_*+2)\}$. Set $s=a_*p$. In particular
\[
 D(p+s)+D<p^2,\qquad rs=\kappa p . \tag{16}
\]
We allow $p$ to divide $d_L$. Write $\nu_p=v_p(d_L)$, and for an
integral polynomial $h$ let $v(h)$ be the minimum valuation at $p$
of its coefficients, with $v(0)=+\infty$. This valuation is additive
on products, since after removing the common powers of $p$ the two
reductions have nonzero product.

For $r-1\le t\le L$ let $\mu_t$ be the minimum of $v$ on the
determinants formed from $r$ of the rows
$U_j=d_LW_{j,L}$, $0\le j\le t$.
For $j<r$ the reduction in Section~3 only multiplies by $Q$.
Thus the first $r$ rows form a lower triangular matrix with diagonal
entries $d_L Q^L/j!$ for $0\le j<r$. As $p>r$ and $p\nmid Q(0)$,
\[
 0\le\mu_t\le r\nu_p .
\]
Starting at $\kappa p$ we can take $r\nu_p+1$ steps of length $p$,
since $(\kappa+r\nu_p+1)p\le L$ by (15).
The nonincreasing integers $\mu_t$ cannot decrease strictly at
every step. Thus, as in \cite[Section~4.2]{Shen2026Ruzsa}, there is a
$K\ge rs$ with $K+p\le L$ and $\mu_K=\mu_{K+p}$.

\section{Descent of the selected indices}

Among the choices of $r$ rows with indices $j_1,\ldots,j_r\le K$
attaining $\mu_K$, choose one minimizing $\sum_i j_i$.
Write $\Gamma$ for their determinant in this order, $\gamma=v(\Gamma)$
and $G_*=\Gamma/p^\gamma$. For $0\le u\le K+p$, let $T_{u,i}$ be
the determinant obtained by replacing row $i$ with $U_u$, divided
by $p^\gamma$. A repeated row gives zero. The equality of the two
minima gives integrality. If $u<j_i$, a replacement attaining the
same valuation would lower the index sum. Hence
\[
 \begin{gathered}
 T_{u,i}\in\mathbb Z[E],\quad T_{j_i,i}=G_*,
 \quad\overline{G_*}\ne0,\\
 u<j_i\quad\Longrightarrow\quad\overline{T_{u,i}}=0.
 \end{gathered} \tag{17}
\]
Here and below bars mean coefficientwise reduction modulo $p$.

We will use the following two consequences of linearity, with all
integer indices $u$ between $0$ and $K+p$ and $f_u\in\mathbb Q[E]$:
\[
 \begin{aligned}
 G_*X_u&=\sum_{i=1}^r T_{u,i}X_{j_i},\\
 \sum_u f_u X_u=0&\quad\Longrightarrow\quad
             \sum_u f_u T_{u,i}=0\qquad(1\le i\le r).
 \end{aligned} \tag{18}
\]
Indeed, Cramer's rule first gives $G_*U_u=\sum_i T_{u,i}U_{j_i}$.
Multiply by $Y$ and cancel the injective $d_LQ^L$ to get the first
identity. Conversely, multiplying a relation among the $X_u$ by
$d_LQ^L$ gives $(\sum_u f_u U_u)Y=0$. Independence of the
components of $Y$ gives $\sum_u f_u U_u=0$. Expand in the replaced
row to get the second assertion.

\begin{lemma}\label{lem:descent}
If $j_i\ge p$, the index $j_i-p$ is also selected. In particular
$\max_i j_i<rp$.
\end{lemma}

\begin{proof}
For $h\in\mathbb Z[E]$ and $n\ge0$ we have
\[
 B_p(N)h(E)X_n=
 \binom{n+p}p h(E)X_{n+p}+\sum_{u<n+p} h_u(E)X_u , \tag{19}
\]
where $h_u\in\mathbb Z[E]$ and $p\mid h$ implies $p\mid h_u$.
To see this, for each term $h_t E^t$ expand
$B_p(T-t)B_n(T)$ in the binomial basis.
Its values at nonnegative integers are integral even when $T-t$
is negative, by $\binom{-m}{p}=(-1)^p\binom{m+p-1}{p}$ for $m>0$.
Thus its initial differences are integers. Comparing leading
coefficients gives the top binomial coefficient in (19),
independently of $t$.

Fix $i$ with $j_i\ge p$ and put $q=j_i-p$.
Apply $B_p(N)$ to the first identity of (18) at $u=q$.
Expand both sides by (19). All indices are at most $K+p$.
By the second part of (18) we can replace every $X_u$ in the
resulting relation by $T_{u,i}$. Only now do we reduce modulo $p$.

On the left, (17) kills all lower terms, leaving
$\binom{j_i}p\overline{G_*}^{\,2}\ne0$.
Indeed, write $j_i=wp+z$ with $0\le z<p$. Since $p\le j_i<p^2$,
we have $1\le w<p$, and comparison of the coefficients of $T^p$ in
$(1+T)^{j_i}\equiv(1+T^p)^w(1+T)^z$ gives
$\binom{j_i}p\equiv w\pmod p$.

On the right, if $j_k>q$ then $p\mid T_{q,k}$ by (17), so every
coefficient in (19) for that term vanishes modulo $p$.
If $j_k<q$ then every index in the expansion is at most $j_k+p<j_i$,
so every corresponding $\overline{T_{u,i}}$ vanishes.
Thus some $j_k=q$. Repeating the descent from any selected index $j$
produces $\lfloor j/p\rfloor+1$ distinct selected indices. There
are only $r$ of them.
\end{proof}

\section{Two positions for the last nonzero term}

\paragraph{The least surviving power of the shift.}
Put $l=rp\le K$. Lemma~\ref{lem:descent} allows us to use (7) at
both lengths $l$ and $L$ for all selected indices.
By uniqueness, $W_{j,L}=Q^{L-l}W_{j,l}$ for $j\le l$. Thus
\[
 d_l^r\Gamma=d_L^r Q^{r(L-l)}
          \det(d_l W_{j_i,l})_{i=1}^r .
\]
The last determinant is nonzero and has degree at most
$rMl=r^2Mp<s$. Remove the full common power of $p$ on each side,
including the contributions of $d_l$ and $d_L$. These powers agree
by additivity of $v$. After reduction the constant factors are
units. Since $p\nmid Q(0)$, powers of $\overline Q$ do not change
the least exponent with nonzero coefficient. Hence this exponent
$i_0$ in $\overline{G_*}$ satisfies $i_0<s$.

\paragraph{Preserving the last term.}
If $\overline b=0$, (2) holds for this prime. Otherwise let $m$
be the last index with $\overline b_m\ne0$. By (1), $0\le m<p$.
Suppose $m>D$. Using (14), define
\[
 F(T)=p^{-rs/p}\prod_{t=0}^{s-1}J(T+t),\qquad x=F(N)b . \tag{20}
\]
For each $\nu$ and each $0\le h<s/p$, the $p$ factors
$v_\nu(T+t)-u_\nu$ with $hp\le t<(h+1)p$ run through all
residues modulo $p$ at every integer $T$, since $1\le v_\nu\le D<p$.
There are $rs/p$ such blocks, so $F$ is integer-valued.
At $T=m$ the unique multiple of $p$ in each block is not divisible
by $p^2$, because (16) and $m>D$ give
\[
 0<v_\nu(m+t)-u_\nu\le D(p+s)+D<p^2.
\]
Consequently $p\nmid F(m)$ and $\overline x$ still ends at $m$.
This use of the second power of $p$ is related to the two-digit
comparison in \cite[Section~2]{Shen2026Ruzsa}.

Write $F=\sum_{u=0}^{rs} f_u B_u$. The coefficients $f_u$ are
integers, being initial differences. As $rs\le K$, (18) yields
\[
 G_*x=\sum_{i=1}^r V_i X_{j_i},\qquad
 V_i=\sum_{u=0}^{rs} f_u T_{u,i}\in\mathbb Z[E]. \tag{21}
\]

\paragraph{Forcing a shift of at least $s$.}
For $0\le k\le s$ we claim that
\[
 \left(\prod_{0\le t<k}J(N+t)\right)b
   =\sum_{\ell\ge k}E^\ell P_{k,\ell}(N)b,\qquad
   \deg P_{k,\ell}\le rk ,
\]
with a finite sum over $\ell$ and rational coefficients.
Start with $P_{0,0}=1$. On multiplying by $J(N+k)$, a term with
$\ell>k$ acquires the factor $J(N+k-\ell)$ to the right of $E^\ell$.
For $\ell=k$, (5) and (14) give
\[
 E^k P_{k,k}(N)J(N)b
 =-\lambda^{-1}\sum_{j=1}^M
 E^{k+j}P_{k,k}(N-j)R_j(N)b .
\]
Every new shift is at least $k+1$ and degrees increase by at most $r$.
This proves the claim by induction.

At $k=s$, expand $p^{-rs/p}P_{s,\ell}=\sum_{u=0}^{rs}c_{\ell u}B_u$
over $\mathbb Q$. Subtracting the resulting expression for $x$ from
the first expansion gives
\[
 \sum_{u=0}^{rs}\left(f_u-\sum_{\ell\ge s}c_{\ell u}E^\ell\right)X_u=0.
\]
The second implication in (18) now gives
$V_i=\sum_{\ell\ge s,u}c_{\ell u}E^\ell T_{u,i}$.
Thus the coefficients of $E^0,\ldots,E^{s-1}$ in $V_i$ vanish over
$\mathbb Q$. Since $V_i$ is integral, $E^s$ divides $V_i$ in
$\mathbb Z[E]$. No reduction of the rational $c_{\ell u}$ is needed.

Reduce (21) modulo $p$. The left side ends at $m-i_0$, since the
term of degree $i_0$ in $\overline{G_*}$ is the only one contributing
there. Each $\overline X_{j_i}$ vanishes beyond $m$, so the right
side vanishes beyond $m-s$. This is impossible since $i_0<s$, even
when $m-i_0<0$. We conclude that $m\le D$. The bound $U$ was
arbitrary, proving (2). By (1), the polynomial
\[
 f(T)=\sum_{j=0}^D b_j B_j(T)
\]
satisfies $a_n=f(n)$ on all of $\mathbb N$. This completes the proof
of Theorem~\ref{thm:main}.\hfill$\square$

\section{Density limits, sharpness and gaps}

\paragraph{Convergent density.}
Suppose $\theta_{\mathcal P}(x)/x\to\alpha>0$.
Then $\rho<e^\alpha$ is equivalent to $a_n=O(c^n)$ for some
$0<c<e^\alpha$. In one direction choose $\rho<c<e^\alpha$
and absorb the finitely many exceptional terms into the constant.
In the other take $n$th roots. Theorem~\ref{thm:main} therefore gives
\cite[Conjecture~1.7]{Kuperberg2022}. Taking all primes gives
$\alpha=1$ by the prime number theorem. Taking the primes congruent
to $1$ modulo $4$ gives $\alpha=1/2$ by the prime number theorem for
arithmetic progressions. These evaluations use prime distribution
theorems. The proof of Theorem~\ref{thm:main} itself only uses (9)
and the assumed lower density.

\paragraph{An endpoint sequence for each fixed set.}
For related constructions see the discussion after Definition~1.6
in \cite{Kuperberg2022}, \cite[Theorem~1(iv)]{DelaygueRivoal2021}
and \cite[Proposition~8.1]{Shen2026Ruzsa}.
Set $M_n=\prod_{p\in\mathcal P,\,p\le n}p$, with empty product $1$.
Choose successive integers $a_n$ starting at $n=0$ by requiring
\[
 M_n\le a_n<2M_n,\qquad
 a_n\equiv a_{n-p}\pmod p\quad(p\in\mathcal P,\ p\le n).
\]
The residues involve earlier terms only. The Chinese remainder
theorem gives exactly one choice in the indicated interval.
Replacing $n$ by $n+p$ gives the required congruences, and
\[
 0\le\log a_n-\theta_{\mathcal P}(n)<\log 2.
\]
When the density tends to $\alpha>0$, we obtain
$a_n^{1/n}\to e^\alpha>1$, ruling out even eventual agreement
with a polynomial. Thus strict inequality is necessary for every
fixed set with a positive density limit.

\paragraph{An oscillating example.}
Let $\mathcal P$ consist of the primes in
$\bigcup_{k\ge0}(4^k,2\cdot4^k]$. At $y=4^k$ the prime number
theorem gives
$\theta_{\mathcal P}(y)=\sum_{i<k}(4^i+o(4^i))=y/3+o(y)$.
Indeed, after deleting a fixed initial segment, the sum of the
errors is bounded by an arbitrarily small multiple of the geometric
sum. Using the same theorem between $y$ and $2y$ gives, uniformly,
\[
 \frac{\theta_{\mathcal P}(x)}{x}=
 \begin{cases}
  1-2y/(3x)+o(1), & y\le x\le 2y,\\
  4y/(3x)+o(1),   & 2y\le x\le 4y .
 \end{cases}
\]
The lower and upper limits are $1/3$ and $2/3$.
For every subset $\mathcal Q\subseteq\mathcal P$ we have
$\theta_{\mathcal Q}(2y)=\theta_{\mathcal Q}(4y)$.
If $\theta_{\mathcal Q}(x)/x$ has a limit, that limit equals
half itself and hence is zero. Thus one cannot obtain a positive
density limit simply by discarding primes from this set.
The theorem applies for $\rho<e^{1/3}$, while the construction
above has $\rho=e^{2/3}$. We do not determine the optimal
threshold for this example.

\section*{Formal verification and provenance}
A Lean 4.37.1 formalization with Mathlib revision
\texttt{58f6e1abecd1} proves Theorem~\ref{thm:main} and (2).
The declaration \texttt{DirectionSeven.real\_cutoff} uses a real
cutoff in the definition of lower density. The code works directly
with powers in the growth estimate and uses a resultant for the
coprimality step. The examples and endpoint argument in Section~9
are separate paper arguments.
The development draws on Shen's implementation \cite{Shen2026Lean}.
In particular, an earlier version used its finite-difference estimate.
The present proof of that estimate expands the difference as a binomial
sum. The formalization does not import Shen's theorem.

The source and build instructions are in the
\href{https://github.com/Guoyu-Wen/kuperberg-conjecture-lean/tree/db48cf0d9e44a2e4de43ff4809321fb7592e4ffa}{GitHub repository}
(revision \texttt{db48cf0d9e44}).
The
\href{https://github.com/Guoyu-Wen/kuperberg-conjecture-lean/blob/db48cf0d9e44a2e4de43ff4809321fb7592e4ffa/verification/Statement.lean}{statement check}
expands the prime sum and iterated differences for comparison with the paper.

OpenAI's Codex was used extensively to develop the
mathematical arguments, generate the Lean proofs and draft the text.
Reviews using Codex and DeepSeek helped identify
steps needing clarification. The local Lean build was checked by
replaying the project declarations with the same Lean kernel over
Mathlib. As of this version, no part of the proof has been checked
and understood step by step by a human.

\end{document}